\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black,pdftitle={An Analytic Giant-Period Theorem for Lorentz-Covariant Event Ants},pdfauthor={T. daesaka}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\ind}{\mathbf{1}}
\title{An Analytic Giant-Period Theorem for Lorentz-Covariant Event Ants}
\author{T. daesaka}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove a previously conjectured infinite family of giant least read periods in a collinear Lorentz-covariant event-ant model. Two ants emit persistent timelike integer-hop signals and turn according to the parity of the signals reaching their current events. Let $c=2\cosh\alpha$ be any integer at least three, let $m\ge3$ be odd, and set $r=3m$ and $M_n=\sinh(n\alpha)/\sinh\alpha$. From an empty memory with separation $k=M_m+zM_r$ along the candidate drift direction, for every integer $z\ge0$, one ant eventually has least read period $r$ and the other has least read period
$3m[1+2\cosh((4m-2)\alpha)]$. This extends a finite-parameter computer-assisted result to a uniformly analytic theorem. The proof identifies actual scattering events, obtains a closed Lucas-sequence expression for the first giant-period terminal, and eliminates all unwanted signals from the finite prefix and from both infinite trajectories. A modular phase-selection lemma removes the outer macroperiod index from the interaction condition, leaving exactly one terminal signal per macroperiod. The same argument proves absence of additional rays from arbitrarily many prepended isolated cycles. No enumeration of a large period or restriction to a finite parameter grid is used in the proof. Independent exact-integer regression tests are supplied.
\end{abstract}

\section{Introduction}
Langton's ant is a deterministic walker that changes local binary memory in response to its present state \cite{langton}; its computational properties and symbolic projections have been investigated in \cite{complexity,symbolic}. In a classical event-ant variant, persistent signals transport the binary memory in spacetime rather than storing it on a spatial graph. The collinear event rule is distinct both from ordinary spatial ants and from discrete Lorentz-covariant quantum walks \cite{arrighi}. An earlier investigation \cite{previous} characterized arithmetic resonances, established a complete two-ant classification in a finite turn-parameter range at $c=6$, and certified a striking giant-period family for $c=3,\ldots,12$ and odd $m=3,\ldots,19$. Each of those 90 cases already covered infinitely many separation offsets, but the full parameter statement was a conjecture.
 
Here we give an analytic proof of that conjecture. Rather than separately checking each family of affine rays by a computer, we identify the only possible phase pairs by strong divisibility of Lucas sequences \cite{mcdaniel}, determine all relevant early scattering events, and exclude competing signals by direction and congruence. In the final stage all outer macroperiod indices disappear from a single modular condition. This settles both the infinite-time dynamics and the parameter quantifiers, including the unbounded offset shift. We reproduce the needed arithmetic, initial trajectories and causal argument so the proof does not rely on the finite computational certificates of \cite{previous}. Our result concerns the stated collinear model, not the conventional planar ant or general non-collinear Minkowski dynamics.

\section{Model and main result}\label{sec:model}
In $\mathbb R^{1,1}$ with metric $-dt^2+dx^2$, put
\[
 U_j=(\cosh(j\alpha),\sinh(j\alpha)),\qquad
 c=2\cosh\alpha\in\Z_{\ge3}.
\]
At an event $(X,g)$, where the frame index $g$ is an even integer, the ant reads
\begin{equation}\label{eq:read}
 b(X)=\sum_{(Y,f)\ \mathrm{emitted}}
 \ind\{X=Y+hU_{f+r+1}\ \text{for some }h\in\Z_{>0}\}\pmod2 .
\end{equation}
Each emission persists at all positive integer hops. The ant emits the ray in direction $U_{g+r+1}$ in its old frame and then advances by
\begin{equation}\label{eq:move}
 g'=g+2-2rb(X),\qquad X'=X+U_{g'} .
\end{equation}
Here $r\ge2$ is an integer, zero denotes white and one black. Simultaneous events read the same old memory and emit separately; zero hops are forbidden. All advances and allowed hops are future timelike. In any inertial frame time increases by at least one per ant event, so chronological construction for finitely many ants is unique and the read sum at any finite time is finite. Translation and simultaneous proper orthochronous Lorentz transformation of events and frame vectors preserve the rule. The construction embeds in a common timelike two-plane in $3+1$ spacetime, without asserting non-collinear results or continuous boost invariance of a fixed integer lattice.

For $s=\sinh\alpha$, define
\[
 M_j=\frac{\sinh(j\alpha)}s,\qquad C_j=2\cosh(j\alpha),\qquad
 P_j=M_jU_{j+1}\quad(j\in\Z).
\]
Thus $M_{-j}=-M_j$ and $P_{j+1}-P_j=U_{2j+2}$. The two ants are A, starting at $(0,0)$ (event and frame), and C, starting at $(kU_{r+1},2r)$, with empty initial memory. All results below count events along an ant's own trajectory, not a coordinate-time period or periodicity of the entire signal field.

\begin{theorem}[Giant-period family]\label{thm:main}
Let $c\ge3$ be any integer, let $m\ge3$ be odd, and set $r=3m$. For every integer $z\ge0$, let
\[
 k=M_m+zM_r,\quad L=C_{4m-2},\quad
 D_0=M_rU_{r+1},\quad D_H=M_rU_{r+3},\quad D_A=M_rU_{m+3}.
\]
From the specified empty-memory initialization, A eventually has a repeating framed read path with least read period $r$ and translation $D_A$. C eventually has a repeating framed read path whose one-period word, starting immediately after a terminal black, is
\begin{equation}\label{eq:word}
 0^r(10^{r-1})^{L-1}10^{r-2}1.
\end{equation}
Its least read period and translation are
\begin{equation}\label{eq:main}
 \boxed{P=r(1+L)=3m\bigl[1+2\cosh((4m-2)\alpha)\bigr]},\qquad
 G=D_0+LD_H.
\end{equation}
The proof is uniform over $c,m,z$.
\end{theorem}
We first prove the case $z=0$, writing $k=M_m$, and extend the offset in Section~\ref{sec:shift}. A separate consequence of the proof is a closed form for the first terminal collision and the complete transient preceding it.

\section{Arithmetic phase selection}\label{sec:arith}
The recurrence $M_{j+1}=cM_j-M_{j-1}$ with $M_0=0,M_1=1$ makes all $M_j$ integers. Also $C_{j+1}=cC_j-C_{j-1}$, $C_0=2$, $C_1=c$; hence $c\mid C_j$ for odd $j$. We use
\begin{align}
 M_{a+b}&=M_aM_{b+1}-M_{a-1}M_b,& M_{2a}&=C_aM_a,\\
 P_b-P_a&=M_{b-a}U_{a+b+1},&
 \det(U_a,U_b)&=sM_{b-a}.\label{eq:ids}
\end{align}
In particular $\gcd(M_a,M_b)=M_{\gcd(a,b)}$ for nonnegative indices. To see this, adjacent terms are coprime, and the addition identity then reduces the gcd by the Euclidean algorithm. Also $M_q^2<M_{2q}$ for $q>0$, since $M_q/C_q<1/(2s)<1$. Consequently, for positive $t$,
\begin{equation}\label{eq:square}
 M_t\mid M_d^2\quad\Longrightarrow\quad t\mid d.
\end{equation}
Indeed otherwise the gcd is at most $M_{\lfloor t/2\rfloor}$, whose square is smaller than $M_t$. We have $s\ge\sqrt5/2>1$; for positive $u,v$, $M_{u+v}>M_uM_v$ follows from the hyperbolic addition formula. The recurrence also gives
\begin{equation}\label{eq:mod}
 M_{r+d}\equiv M_{r+1}M_d,\quad M_{r+1}^2\equiv1,
 \quad M_{2r+d}\equiv M_d\pmod{M_r}.
\end{equation}
We will use geometric directions in several rest frames. Independently, in integer coordinates $(T,Z)=(2t,x/s)$ all vectors lie in
$\Lambda_c=\{(T,Z)\in\Z^2:T-cZ\equiv0\pmod2\}$ and $U_j$ is primitive: its coordinates $((T-cZ)/2,Z)=(-M_{j-1},M_j)$ are coprime. A lattice difference parallel to $U_j$ therefore has an integer coefficient in that direction. The sign of the coefficient is positive exactly when the difference is future timelike.

Let $\mathcal H(d)=M_dM_{r-d}$. By \eqref{eq:mod} it is $r$-periodic modulo $M_r$ and symmetric under $d\mapsto r-d$. Consider two positions of the form $B+P_a+M_rV$ and $B'+P_l+M_rV'$, where $V,V'$ are lattice vectors and $B'=B$ or $B'-B=kU_{r+1}$. An emitted direction from phase $j$ is $U_{2j+r+1}$, or the same index increased by $2r$ (the high frame at a distinguished phase). Its determinant with the difference must vanish. All translations that are multiples of $M_r$ disappear in the resulting congruence modulo $M_r$, also when the frame is increased by $2r$.

\begin{lemma}[Phase selection]\label{lem:phase}
For equal base classes $B'=B$, a necessary condition for a ray from phase $l$ to phase $a$ is $a\equiv l\pmod r$.
For $B'=B+kU_{r+1}$, label the $B$ family A and the $B'$ family C. In the hypotheses of Theorem~\ref{thm:main}, with $k=M_m$, the only possible cross-phase types modulo $r$ are
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Direction & Sender phase & Receiver phase\\
\midrule
C to A & $m$ & $0,\ 2m$\\
C to A & $0$ & $0$\\
A to C & $2m$ & $0,\ m$\\
A to C & $0$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
These are necessary conditions, not assertions of positive hops.
\end{lemma}
\begin{proof}
In the first case the determinant condition is $\mathcal H(a-l)\equiv0\pmod{M_r}$, whence \eqref{eq:mod} and \eqref{eq:square} give $r\mid a-l$. For the cross cases, with receiver phase $a$ and C sender phase $l$, the determinant is
\begin{equation}\label{eq:cong}
 \mathcal H(a-l)\equiv kM_{2l}\pmod{M_r}.
\end{equation}
For an A sender of phase $a$ and C receiver $l$, it is $\mathcal H(l-a)\equiv-kM_{2a}$. Put $R=M_r/k=C_m^2-1$. Reduction modulo $M_m$ and \eqref{eq:square} require $m$ to divide the phase difference. If that difference is zero modulo $r$, then $R\mid M_{2l}$ (or $M_{2a}$). Since $r$ is odd, every proper divisor of $r$ is at most $m$, and thus $\gcd(M_r,M_{2l})\le k$ unless $r\mid l$. As $R>k$, the phase must be zero.
 
Otherwise the difference is $\pm m$ modulo $r$, and $\mathcal H(\pm m)=kM_{2m}$ modulo $M_r$. The C sender must satisfy $M_{2l}\equiv M_{2m}\pmod R$. Choose $0\le l<r$. For $l\ne m,2m$ the identity
$M_{2l}-M_{2m}=C_{l+m}M_{l-m}$ bounds the gcd of the difference with $M_r$ by $k^2$: each factor has gcd at most $k$ by strong divisibility, $C_i\mid M_{2i}$, and the oddness of $r$. But $R>k^2$. At $l=2m$ the difference is $-2M_{2m}$ modulo $M_r$, and $R>2M_{2m}$. For the latter bound note $C_m>2M_m$ and integrality, so $C_m^2-1-2M_mC_m\ge C_m-1>0$. Thus $l=m$ is the only C sender of nonzero phase. The sign-reversed condition for A is equivalent, using $M_{-j}=-M_j$, to $-a\equiv m\pmod r$. This yields the table.
\end{proof}

\begin{lemma}[Isolated drift]\label{lem:single}
An ant starting alone with empty memory and frame zero follows $0^r(10^{r-1})^\infty$, with translation $D_0$ per $r$ reads. The boosted and translated version has the corresponding boosted translation.
\end{lemma}
\begin{proof}
The candidate positions are $P_j+nD_0$ for $0\le j<r,n\ge0$, with initial phase zero white and frame zero, later phase zero black and frame $2r$, and phase $j\ge1$ white and frame $2j$. These positions and frames obey \eqref{eq:move}. The initial stationary ray in the $U_{r+1}$ rest frame reaches subsequent phase-zero events at positive integer hops $nM_r$ and no other phase. Lemma~\ref{lem:phase}'s equal-base assertion (valid for all $r$) requires every other ray to have equal sender and receiver phase; the difference is then parallel to $D_0$, not to its nonstationary emission direction. The initially proposed parity is therefore exact, and causal uniqueness proves the candidate. Translation and boosting preserve the rule.
\end{proof}

\section{Initial scatterings and the intermediate low path}\label{sec:initial}
Use $z=0$ and $k=M_m$ until Section~\ref{sec:shift}. We write the rest-frame spatial coordinate relative to $U_b$, divided by $s$, as $x_b(V)=\det(U_b,V)/s$. Thus $x_b(U_j)=M_{j-b}$, and a positive hop in a direction with positive $x_b$ strictly increases $x_b$.

\subsection{First two physical scatterings}
The initial ordinary A candidate has positions $P_a+nD_0$, $0\le a<r$, and C has positions $kU_{r+1}+P_l+pD_0$, $0\le l<r$, with index $n,p\ge0$. C phase zero reads black from A's origin ray, all other C phases white, and the ordinary frames are as in Lemma~\ref{lem:single}, except C's first phase zero has frame $2r$. Nonstationary self-rays cannot affect either candidate.
 
\begin{proposition}[First two switches]\label{prop:first}
A's read at $X_1=D_0$ is white instead of the isolated black. Its next departure from the high-drift isolated candidate is a black at
\begin{equation}\label{eq:X2}
 X_2=P_{2m}+n_*D_H,\qquad n_*=M_{2m}/c,
\end{equation}
with frame $4m$. Through this event C retains its ordinary candidate. The C sources of these switches have phase $m$ and cycle indices $0$ and $M_{2m-2}/c$, respectively, with hops $k$ and $M_r$.
\end{proposition}
\begin{proof}
For the first switch, use Lemma~\ref{lem:phase}. C phase $m$ to A phase $a=0$ has difference $(n-p-1)D_0+kU_{5m+1}$ because $D_0-P_{2m}=kU_{5m+1}$ and $P_{2m}=P_m+kU_{r+1}$. Thus $n=p+1$ and hop $k$; the first is at $n=1,p=0$. The possible target $a=2m$ instead gives difference $(n-p)D_0$, with no positive hop in the emitted direction. Phase-zero nonstationary emissions to phase zero cannot reach it because the differences lie along $D_0$. For A phase $2m$ to C phase $m$, the difference is $(p-n)D_0$; for target zero it is $-P_m+(p-n)D_0$. Using $kC_r=M_{4m}-M_{2m}$ (the hyperbolic addition formula), parallelism in the latter case requires $(p-n)M_{4m}=M_{4m}-M_{2m}$, impossible for an integer difference. A phase-zero nonstationary ray cannot reach C phase zero. The origin ray and the single C ray therefore yield a white at $X_1$ and no earlier correction.

The white at $X_1$ completes $r$ whites from the earlier A seed at $P_1$ of frame $2$. The subsequent high candidate has positions $P_a+nD_H$, $1\le a\le r,n\ge1$, with high frame $2r+2$ and black at $a=1$, other phases white with frame $2a$. This is its isolated candidate from $P_1$. Every such position has
\[
 x_{r+1}=nM_rM_2+M_aM_{a-r}>0,
\]
because $-M_aM_{a-r}\le (\cosh(r\alpha)-1)/(2s^2)<M_rM_2$. All its emissions go right in that frame, whereas ordinary C positions have $x_{r+1}\le0$. The earlier phase-zero origin signal cannot reach A's positive spatial coordinate, and the rest of its initial trajectory from $P_1$ is part of its isolated candidate. No earlier ordinary A-to-C ray other than the origin ray was possible in the first part of the proof.
 
For C phase $l=m$ to A phase $a=2m,r$, the difference before any correction is $nD_H-pD_0$ and the same difference plus $kU_{5m+1}$, respectively. Parallelism in either case requires
$nM_{2m-2}=pM_{2m}$. Strong divisibility gives the first possible positive $n=n_*$ and $p=M_{2m-2}/c$. At $a=2m$ the positive hop is $M_r$, by
\[
 M_{2m}U_{r+3}-M_{2m-2}U_{r+1}=cU_{5m+1}.
\]
The other target is later in the cycle. The only remaining nonstationary C sender is phase zero to $a=r$. Its direction is $U_{3r+1}$; spatial matching in the $U_{r+1}$ rest frame gives $h=n c/C_r$. Since odd $r$ makes $C_r/c$ a positive integer and $C_r>M_{2m}$, no earlier positive hop is possible. Hence the stated second black is the first failure of the high candidate.
\end{proof}

\subsection{Passage from the second switch to the two simple drifts}
Introduce the integer $Q=M_{2m+2}/c$ and set
\begin{equation}\label{eq:X0}
 X_0=QD_0=X_2+M_m U_{1-m},\qquad
 X_3=X_0+kU_{r+1},\qquad X_4=X_0+P_{2m}.
\end{equation}
Indeed $M_{2m+2}U_{r+1}-M_{2m}U_{r+3}=cU_{m+1}$ and $P_{2m}+M_mU_{1-m}=M_rU_{m+1}$. Also $X_4-X_3=P_m$. Following the black at $X_2=X_0+P_{-m}$, consider the $r$ white events
\[
 X(a)=X_0+P_a,\qquad -m+1\le a\le2m,
\]
of frame $2a$. C is to stay on its old candidate until $X_3$, where its phase-zero black is switched to white. (All uses of these coordinates below are for the proposed candidate until their bits are verified.)
 
\begin{proposition}[Intermediate scatterings]\label{prop:middle}
These candidates are the actual trajectories through $X_4$. All $r$ proposed A reads are white. At $X(0)=X_0$, exactly two rays arrive: the original stationary A ray and C phase $m$ in old cycle $Q-1$. Exactly two stationary rays arrive at $X_3$: the original A ray and A's new ray at $X_0$. Every other A read on this segment has no ray. C's old black at $X_3$ is white. 
\end{proposition}
\begin{proof}
We exclude all unwanted signals.

\paragraph{Old C to A.}
Write old C positions as $X_0+kU_{r+1}+P_l+pD_0$, so the original cycle index is $Q+p$. For $l=m$ only $a=0,2m$ in the A segment survive Lemma~\ref{lem:phase}. At $a=0$ the difference is $-(p+1)D_0+kU_{5m+1}$; hence $p=-1,h=k$. At $a=2m$ it is $-pD_0$, admitting no positive hop in the emitted direction. For $l=0$, only $a=0$ is possible; its difference $-(k+pM_r)U_{r+1}$ cannot give a positive hop of $U_{3r+1}$. This leaves just the C ray to $X_0$.

\paragraph{Old A to A.}
The origin's stationary ray reaches only $a=0$ with hop $QM_r$. For a nonstationary initial or high A source $P_j+nD_H$ (initial $n=0$, later $1\le n\le n_*$), phase selection requires $r\mid a-j$. If $a\ge0$, the initial source is $j=a$ (or $j=r$ when $a=0$) and the difference is along $D_0$, so no nonstationary ray can arrive. Every high A source has $x_{r+1}>0$ and points rightwards; the targets $a\ge0$ have $x_{r+1}\le0$.
If $-m<a<0$, the only possible phase is $j=a+r=b$, with $2m<b<r$. The determinant equation for direction $U_{2b+r+1}$ is
\[
 QM_{2b}-nM_{2b-2}=M_{2r}.
\]
The identity $QM_{2b}-n_*M_{2b-2}=M_{2m+2b}>M_{2r}$ requires $n>n_*$, impossible for earlier emissions. Thus no unwanted A-prefix ray reaches the proposed low path.

\paragraph{New self-rays.}
The $X_2$ emission in direction $U_{7m+1}$ does not match any difference $P_a-P_{-m}$ of direction $U_{a-m+1}$. For two distinct new A phases $a<b$, the identity for $P_b-P_a$ shows that the direction $U_{2a+r+1}$ matches it only if $b-a=r$, outside this segment. The only two hits on the segment have therefore been the two at $X_0$, giving even parity.

\paragraph{New A to old C and temporal order.}
The $X_2$ emission starts at positive $x_{r+1}$ and moves right, so cannot reach the old C candidate. For the new A segment, Lemma~\ref{lem:phase} permits only $a=0$ or $2m$. The $a=2m$ event is $X_4=X_3+P_m$, later than $X_3$. The ray at $a=0$ is stationary in the old drift frame and reaches the C phase-zero candidate first at original cycle $Q$, namely $X_3$, with hop $k$. The old A origin ray supplies the other hit there. Old high A emissions cannot reach the old C trajectory, and the earlier ordinary nonstationary A rays were excluded in Proposition~\ref{prop:first}. C otherwise keeps its ordinary bits. After its white at $X_3$ its next event is $X_3+U_{2r+2}$. This is later in the original time coordinate than $X_4=X_3+P_m$, since $\cosh((6m+2)\alpha)>M_m\cosh((m+1)\alpha)$: the latter is $\sum_{h=1}^m\cosh(2h\alpha)<\cosh(2m\alpha)/(1-2e^{-2\alpha})$. Thus there is no extra C event before $X_4$; the $X_3$ emission itself is already included in the old phase-zero check. All proposed reads through $X_4$ are valid, so chronological uniqueness proves the proposition.
\end{proof}

\section{The first terminal: determination of its position}\label{sec:terminal}
From Proposition~\ref{prop:middle}, A has the candidate
\begin{equation}\label{eq:Atail}
 A(a,n)=X_0+P_a+nD_A,\qquad -m+1\le a\le 2m,\quad n\ge0 .
\end{equation}
At $a=-m+1$ the first event is white with frame $-2m+2$, and subsequent ones are black with frame $4m+2$. The other phases are white with frame $2a$. This is the isolated candidate from the first white after $X_2$, of translation $D_A$. C has the high candidate
\begin{equation}\label{eq:Ctail}
 C(j,u)=X_3-D_0+P_j+uD_H,\qquad 1\le j\le r,\quad u\ge1
\end{equation}
with black at $j=1$ in frame $2r+2$, otherwise white in frame $2j$. It is the isolated candidate from C's phase 1 in the old cycle $Q-1$; its $r$ initial whites include $X_3$. Both trajectories obey the move rule through their proposed next deviations.

It is convenient to put
\begin{equation}\label{eq:W}
 W_q=M_{2q}/c,\quad A_*=W_{3m-1},\quad B_*=W_{2m-1},\quad F_*=W_{2m}-W_m .
\end{equation}
The sequence $W_q$ has initial terms $0,1$ and recurrence parameter $C_2=c^2-2$. Define
\begin{equation}\label{eq:N}
 \boxed{N=W_{3m-1}-W_{3m-2}-C_{4m-2}} .
\end{equation}
\begin{theorem}[First terminal]\label{thm:firstterminal}
Both paths \eqref{eq:Atail}--\eqref{eq:Ctail} occur until C's terminal
\[
 T=X_3+ND_H
\]
at frame $2r$. At this event C reads black rather than the high candidate's white. There is exactly one arriving external ray, along $U_{7m+1}$, from $X_4+p_*D_A$, where
\begin{equation}\label{eq:sourceN}
 p_*=(B_*N-F_*)/A_*\in\Z_{\ge0}.
\end{equation}
In particular the high stage lasts $N$ cycles, whose closed-form count requires no modular inverse calculation.
\end{theorem}
\begin{proof}
We verify the proposed candidate until the declared terminal, first excluding all old emissions and then selecting the new cross rays.

\paragraph{C's old self-memory.}
Use original old-cycle index $p$ for C positions $kU_{r+1}+P_l+pD_0$. For $l\ge1$ phase selection requires $j=l$, and through $X_3$ we have $p\le Q-1$. The difference with \eqref{eq:Ctail} is $(Q-1-p)D_0+uD_H$. Its direction lies between $r+1$ and $r+3$, inclusive. The old emission direction $2l+r+1$ is at least $r+3$, so only $l=1,p=Q-1$ can hit. This is exactly the stationary-in-high-frame origin of the isolated high candidate, with hops $uM_r$. For $l=0$ we have $j=r$ and difference $(Q-p)D_0+uD_H$ with $p\le Q$; the emission direction is $3r+1$, outside the cone. No additional old self-ray affects C. Intrinsic high-candidate reads follow Lemma~\ref{lem:single}.

\paragraph{All past A and C, and new high C, to A.}
In the $U_{r+1}$ rest frame, all A points of \eqref{eq:Atail} with $n\ge1$ have negative spatial coordinate. For $a\ge0$ this follows from $x_{r+1}(P_a)\le0$ and $x_{r+1}(D_A)<0$. For negative $a$ the maximum of $x_{r+1}(P_a)$ on the allowed phases is at $a=-m+1$; here $P_{-m+1}+D_A=P_{2m+1}$ whose spatial coordinate is negative. The old high A points through $X_2$ and all new high C points are at positive spatial coordinate with rightward emissions. The old A stationary origin ray at zero cannot reach the negative A positions either.
 
For an initial A nonstationary emission, same-base selection requires $j\equiv a\pmod r$. For $a\ge0$ this is $j=a$ or $j=r$ when $a=0$; the new position is strictly left of it. For $a<0$ it is $j=a+r$, with spatial displacement
\[
 x_{r+1}(P_a+nD_A-P_{a+r})
   =M_r(-nM_{2m-2}-M_{2a})\le0
\]
since $\abs a\le m-1$. This precludes a positive hop of a rightward ray. For old C nonzero phase $l=m$, its only A target phases are $0,2m$. Its spatial coordinate is $-kM_{2m}$, while either new A target for $n\ge1$ has coordinate at most $-M_rM_{2m-2}<-kM_{2m}$. The last inequality follows from $M_r=M_{3m}>M_mM_{2m}$ and $M_{2m-2}\ge1$. Old C phase zero is on the spatial axis and points right. These exclusions are uniform for all $n\ge1$. The first cycle $n=0$ of A was already proved in Proposition~\ref{prop:middle}. Thus its own isolated reads are valid under the present C candidate.

\paragraph{Old A to high C.}
The old origin ray is stationary in the $U_{r+1}$ rest frame, whereas every high C event is right of it. Other old A sources are $P_b+nD_H$, with $n=0$ for initial events and the earlier bounds for high events, including $X_2$. Phase selection leaves $(b,j)=(2m,m),(2m,r),(r,r)$ only. The differences to the high candidate are respectively
\begin{align*}
 &(Q-1)D_0+(u-n)D_H,\\
 &(Q-1)D_0+(u-n)D_H+P_r-P_m,\\
 &(Q-1)D_0+kU_{r+1}+(u-n)D_H .
\end{align*}
All have strictly negative spatial coordinate in the $U_{r+3}$ frame, whereas their emission directions $U_{7m+1}$ and $U_{3r+1}$ have positive spatial coordinate there. For the middle case the coordinate is
$-(Q-1)M_rM_2+M_{2m}M_{m-2}<0$, since $M_{2m}M_{m-2}<M_{3m-2}<M_r$ and $Q-1\ge1$. This proves exclusion for all $u\ge1$, regardless of the past source index.

\paragraph{New A to high C.}
The only types left by Lemma~\ref{lem:phase} are $(a,j)=(0,r),(2m,m),(2m,r)$. The $a=0$ emission is stationary in the old common drift frame and at nonpositive spatial coordinate, while C is strictly right of the axis. The $a=2m$ source is $X_4+pD_A$, $p\ge0$, in direction $U_{7m+1}$. Using $P_{2m}-P_m=kU_{r+1}$ and $M_{4m}-M_{2m}=k C_r$, the determinants for the two remaining targets give
\begin{align}
 B_* u-A_*p&=W_{2m} &&(j=m),\\
 B_* u-A_*p&=F_* &&(j=r).\label{eq:two}
\end{align}
Since $\gcd(3m-1,2m-1)=1$, strong divisibility of $W_q$ gives $\gcd(A_*,B_*)=1$. The recurrence yields
\[
 W_aW_{b-1}-W_{a-1}W_b=W_{b-a},\qquad
 W_{2b-j}\equiv-W_j\pmod{W_b}.
\]
It follows that $B_*W_{3m-2}\equiv W_m\pmod{A_*}$ and
$B_*L=W_{4m-2}\equiv-W_{2m}\pmod{A_*}$. Hence the least positive solutions of the two necessary congruences in \eqref{eq:two} are
\[
 N_{\rm alt}=A_*-L\quad(j=m),\qquad
 N=A_*-L-W_{3m-2}\quad(j=r).
\]
Indeed $0<N<N_{\rm alt}<A_*$: $L=C_{4m-2}=W_{2m}-W_{2m-2}<W_{2m}\le W_{3m-2}$ and $A_*>2W_{3m-2}$ by the recurrence with parameter $C_2\ge7$. Thus even the necessary condition for target $m$ cannot occur before $T=X_3+ND_H$.
 
At target $j=r,u=N$, equation \eqref{eq:sourceN} gives an integer $p_*$, nonnegative because $0<F_*<A_*$ and $B_*N>0$. The displacement $E=-P_m+ND_H-p_*D_A$ is parallel to $U_{7m+1}$, and
\[
 \det(U_{m+3},E)=s(kM_2+NM_rM_{2m})>0 .
\]
Its hop is therefore positive, and integrality follows from lattice primitivity. The sender index is unique for the fixed receiver. No earlier external ray exists and C's intrinsic terminal read is white, so exactly this ray makes it black. All candidate reads before it are justified, proving the theorem by causal uniqueness.
\end{proof}

\section{Infinite macroperiod and the full memory audit}\label{sec:macro}
Having proved an actual terminal at $T$, define $L=C_{4m-2}$ and $G=D_0+LD_H$. For C consider the paths
\begin{equation}\label{eq:macro}
 Y(i,j,a)=T+iG+P_j+aD_H,\qquad
 i\ge0,\quad 1\le j\le r,\quad 0\le a\le L .
\end{equation}
Here $i$ is an outer (macroperiod) index. The first block $a=0$ is entirely white. In the high blocks $a\ge1$, phase $j=1$ is black of frame $2r+2$; other frames are $2j$ and all their reads are white except the last at $j=r,a=L$, which is black. A is to keep \eqref{eq:Atail}. These are prescribed candidates, not yet their verification.
 
The terminal $Y(i,r,L)=T+(i+1)G$ has frame $2r$ and a black read gives next frame 2. The next low path has increments $U_{2j}$. The transition from $a=0,j=r$ to $a=1,j=1$ obeys $P_1+D_H-D_0=U_{2r+2}$. From each high black the update is frame 4 and the usual $r$-cycle continues. Thus the geometry is connected and ordered, with no duplicated start/end event. The remaining issue is parity at every event, including both infinite tails and every old source.

\begin{lemma}[Intrinsic macroperiod self-memory]\label{lem:macroself}
For the candidate \eqref{eq:macro}, no ray between distinct outer macroperiods can arrive. Within one macroperiod the only intrinsic hits are from the low phase $j=1,a=0$ to its own high phase $j=1,a\ge1$, at hop $aM_r$. This assertion about the prescribed path holds for any positive integer $L$.
\end{lemma}
\begin{proof}
Since both translations contain the factor $M_r$, same-base phase selection requires sender and receiver to have the same phase $j$. Their difference is
\begin{equation}\label{eq:selfdiff}
 (i-i')D_0+[(i-i')L+a-b]D_H,
\end{equation}
where $i',b$ are the sender indices. A later macroperiod cannot send into an earlier one, since all hops are future directed. If $i>i'$, the coefficient of $D_0$ is positive and that of $D_H$ is nonnegative ($0\le a,b\le L$). The direction lies in $[r+1,r+3)$, strictly below every emitted direction in the candidate ($g\ge2$). Thus no such ray exists. For $i=i'$ the difference equals $(a-b)D_H$. The only phase and frame that emit parallel to $D_H$ is the low white at $j=1,b=0$ (frame 2); positive hops to the high events are precisely as stated. This gives the intrinsic high blacks and no other black.
\end{proof}

\begin{lemma}[Old memory and C-to-A exclusion]\label{lem:past}
All C emissions before or at $T$ fail to reach the macroperiod path \eqref{eq:macro}. So do all A emissions before and including $X_2$. No ray from the proposed C macroperiods reaches the A tail.
\end{lemma}
\begin{proof}
For an old ordinary C source $kU_{r+1}+P_l+pD_0$, same-base phase selection requires $j=l$ if $l\ge1$ or $j=r$ if $l=0$. The differences are, respectively,
\[
 (Q-p+i)D_0+(N+iL+a)D_H,\qquad
 (Q-p+i+1)D_0+(N+iL+a)D_H .
\]
Here $p\le Q-1$ for $l\ge1$ and $p\le Q$ for $l=0$, so they lie in $[r+1,r+3)$ and cannot be parallel to the old emitted directions (at least $r+3$). For an old high C source $X_3-D_0+P_l+uD_H$ through $T$, with $u\le N$, the matched-phase difference is
\[
 (i+1)D_0+(N-u+iL+a)D_H .
\]
Again the coefficients have the requisite signs, giving the same exclusion, including the terminal emission at $T$.

For old nonstationary A sources the phase selection in Theorem~\ref{thm:firstterminal} remains valid because the macroperiod displacement is a multiple of $M_r$. Relative to the hypothetical high receiver of the same phase with $u=N+iL+a$, the macroperiod receiver is translated by $(i+1)D_0$. This makes the strictly negative $U_{r+3}$-frame spatial differences in that theorem still more negative. Thus none of the old A nonstationary rays can arrive. The old origin stationary ray cannot arrive either, since the macro events have
\[
 x_{r+1}(Y(i,j,a))=(N+iL+a)M_rM_2+M_jM_{j-r}>0.
\]
Here the same high-position bound as in Proposition~\ref{prop:first} applies, as $N\ge1$. Every C macroperiod emission points right in the old common drift frame, while all A points after $X_4$ are strictly left of its spatial axis, as proved in Theorem~\ref{thm:firstterminal}. This precludes every C-macro-to-A ray. Earlier A and C emissions to all A points too were excluded there uniformly in $n\ge1$. Therefore A retains its simple candidate with no further interference.
\end{proof}

\begin{proposition}[Only the synchronized terminal rays]\label{prop:sync}
The A path \eqref{eq:Atail} supplies exactly one ray to each C terminal $T+(i+1)G$ and no ray to the other C macroperiod events.
\end{proposition}
\begin{proof}
The phase-selection lemma again permits only A phase zero to C phase $r$, or A phase $2m$ to C phase $m$ or $r$. Phase zero emits a stationary ray on the nonpositive side of the old common drift axis, so cannot reach C. A phase $2m$ emits from $X_4+pD_A$ in direction $U_{7m+1}$. Its displacement to the C receiver is
\[
 P_j-P_m+iD_0+(N+iL+a)D_H-pD_A.
\]
Taking the determinant and dividing by $sM_rc$ gives
\begin{align}
 B_*(N+iL+a)+iW_{2m}-A_*p&=0 &&(j=m),\\
 B_*(N+iL+a)+iW_{2m}+W_m-A_*p&=0 &&(j=r).
\label{eq:outer}
\end{align}
Since $B_*L\equiv-W_{2m}\pmod{A_*}$, the entire outer index $i$ cancels from both congruences. For $j=m$ we need $N+a\equiv0\pmod{A_*}$, impossible because
$0<N\le N+a\le N+L=A_*-W_{3m-2}<A_*$. For $j=r$, using $B_*N\equiv W_{2m}-W_m$, the condition is $a\equiv L\pmod{A_*}$, and $0\le a\le L<A_*$ leaves precisely $a=L$. No other macroperiod event is a possible receiver.

For these terminals existence is explicit:
\begin{equation}\label{eq:sync}
 G=C_{2m-2}D_A+M_rU_{7m+1}.
\end{equation}
To see it, $C_{4m-2}U_{3m+3}=U_{7m+1}+U_{5-m}$, and $U_{3m+1}+U_{5-m}=C_{2m-2}U_{m+3}$. If the first terminal $T$ was reached from $X_4+p_*D_A$ at hop $h_*>0$, then $T+(i+1)G$ is reached from $X_4+[p_*+(i+1)C_{2m-2}]D_A$ at hop $h_*+(i+1)M_r$. These are positive integer hops from actual candidate senders with nonnegative indices. The sender index is unique, since $D_A$ and the emission direction are linearly independent. This proves both existence and uniqueness at every terminal.
\end{proof}

\begin{corollary}\label{cor:z0}
Theorem~\ref{thm:main} holds for $z=0$.
\end{corollary}
\begin{proof}
Lemmas~\ref{lem:macroself}--\ref{lem:past} and Proposition~\ref{prop:sync} certify every read in both infinite paths and all previously verified prefixes. The C terminal's intrinsic white is flipped by precisely one external ray. The connected candidate geometry and causal uniqueness therefore give the actual trajectories forever. The A word has one black per $r$ reads, hence least period $r$. In C's word \eqref{eq:word}, the gap between consecutive black reads is ordinarily $r$ but there is precisely one gap $r+1$ and one gap $r-1$ per full macroperiod. Any read period must preserve occurrences of the $r+1$ gap. They occur once per $r(L+1)$ reads, so the least period is exactly $r(L+1)$. The translations are the sums of the candidate displacements.
\end{proof}

\section{Unbounded separation shifts}\label{sec:shift}
\begin{proposition}[Arbitrarily many prepended cycles]\label{prop:offset}
For every integer $z\ge0$ the initial separation $k+zM_r$ with $k=M_m$ has the same eventual paths as the case $k$, up to a common translation and the prepended A reads.
\end{proposition}
\begin{proof}
For $z>0$ shift the coordinate origin to $zD_0$. Before this event only A has started, and follows its isolated drift. At the shifted origin it reads black in frame $2r$, producing frame 2, the same successor as the frame-zero white at the origin of the base case. C starts strictly later, at the translated separation $kU_{r+1}$. The origin stationary ray is replaced by the earlier ray emitted at $-zD_0$; positive integer hops on the shifted future line are unchanged (only their index increases by $zM_r$). Apart from this ray, the additional nonstationary emissions lie in the overcover
\begin{align}
 E_0 &: -\ell D_0,\quad \ell\ge0,\quad \text{direction }U_{3r+1},\\
 E_j &: P_j-\ell D_0,\quad 1\le j<r,\quad \ell\ge1,\quad
 \text{direction }U_{2j+r+1}.\label{eq:extra}
\end{align}
The actual finitely many emissions are a subset. It suffices to prove absence of hits from this overcover in the whole candidate after translation, without any bound on $\ell$.
 
\paragraph{A recipients.}
For A's ordinary initial trajectory, equal-base selection requires the same phase, giving a difference parallel to $D_0$, incompatible with any nonstationary extra ray. This includes nonstationary rays aimed at the shifted origin. During the high A stage the matched-phase differences are $\ell D_0+nD_H$ for $E_j$ and $(\ell+1)D_0+nD_H$ for $E_0$ (receiver phase $r$). They lie in $[r+1,r+3)$, below the emission direction. On the A low segment of Proposition~\ref{prop:middle}, the $a\ge0$ same-phase difference is still parallel to $D_0$; for negative $a$ the exclusion of the old A ray is strengthened by replacing $Q$ with $Q+\ell$ in that proposition's determinant inequality. On the subsequent A path with $n\ge1$ the negative spatial-difference comparisons of Theorem~\ref{thm:firstterminal} are unchanged by translating a source backwards along $D_0$.

\paragraph{C recipients.}
For C's ordinary trajectory, phase selection leaves $E_{2m}$ to phase $m$ or zero, or $E_0$ to phase zero. For phase $m$ the $E_{2m}$ difference is $(p+\ell)D_0$, not parallel to its direction. For phase zero the difference is $-P_m+(p+\ell)D_0$ and parallelism would require
$(p+\ell)M_{4m}=M_{4m}-M_{2m}$, which has no integer solution. The $E_0$ difference is along $D_0$, so it cannot give a positive nonstationary hop. For C's high trajectory and its macroperiods, the old A exclusions in Theorem~\ref{thm:firstterminal} and Lemma~\ref{lem:past} apply to the same phases; translating the initial A source backwards by $\ell D_0$ (or $(\ell+1)D_0$ when regarding $E_0$ as phase $r$) makes the already strictly negative $U_{r+3}$-frame coordinate of the displacement still more negative. Hence there are no new rays to these C trajectories.
 
At the shifted origin the earlier stationary ray accounts for the black; other rays are excluded. Subsequently the original stationary ray and its replacement yield identical read contributions. Because all the extra nonstationary rays have no hit, the base-case geometry, read parity, and emissions are retained by chronological uniqueness. This proves the proposition and completes the proof of Theorem~\ref{thm:main}.
\end{proof}

\section{Closed-form transient and numerical cross-checks}
The analytic proof yields exact positions and frame changes for the important events before the asymptotic cycle. For convenience, the main positions in the base-offset case $z=0$ are collected in Table~\ref{tab:transient}. The event $X_4$ is a white, not a new positive-hop collision; we distinguish it from the actual forced black at $T$.
\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lllp{49mm}@{}}
\toprule
Event & Ant & Position & Actual read / role\\
\midrule
$X_1$ & A & $D_0$ & White (two rays); common drift ends\\
$X_2$ & A & $P_{2m}+n_*D_H$ & Black; lowers frame\\
$X_0$ & A & $QD_0$ & White (two rays); new stationary ray\\
$X_3$ & C & $X_0+kU_{r+1}$ & White (two rays); high drift begins\\
$X_4$ & A & $X_0+P_{2m}$ & White (no ray); simple drift begins\\
$T$ & C & $X_3+ND_H$ & Black (one ray); giant cycle begins\\
\bottomrule
\end{tabular}
\caption{Key events for $z=0$, with $n_*=M_{2m}/c$, $Q=M_{2m+2}/c$, and $N$ from \eqref{eq:N}. The additional-offset case translates these positions by $zD_0$.}
\label{tab:transient}
\end{table}

For fixed $c$, the least giant period grows exponentially in $m$ because $L=e^{(4m-2)\alpha}+e^{-(4m-2)\alpha}$. The giant read sequence is a periodic binary sequence of one ant and its framed path has translation $G$; neither the complete memory field nor its coordinate-time period is claimed to be periodic. The proof also supplies an exact terminal count \eqref{eq:N} and sender index \eqref{eq:sourceN}; their large integers need not be iterated.
 
Four Python regression programs using only the standard library were developed as regression checks of the proof. They use exact lattice determinants, an independent linear Diophantine solver and index-interval constraints, not the previous JavaScript intersection engine. On $c=3,\ldots,16$ and odd $m=3,\ldots,31$ (210 pairs) the numbers of checked phase or ray-family pairs are reported in Table~\ref{tab:audit}. Earlier saved certificates for all 90 pairs were also compared against the derived key positions, terminal counts, and macroperiod translations. All checks agreed. The solver was cross-checked against direct enumeration of 3,500 finite small-index rectangles. Even where a family index is unbounded, its exact integer condition is checked without time enumeration. These finite parameter checks are regression evidence, not the proof of the unbounded theorem: the analytic selection, interval/sign exclusions, synchronization, and causality arguments above are what establish all parameters and all time.
\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Regression target & Parameter pairs & Checks\\
\midrule
Initial scattering rays & 210 & 2,760,030\\
Intermediate scattering rays & 210 & 3,119,760\\
Ray families up to first terminal & 210 & 5,530,770\\
Macroperiod modular phase checks & 210 & 2,094,120\\
Extra rays to one-index families & 210 & 3,447,360\\
\midrule
Total (excluding solver unit tests) & &16,952,040\\
\bottomrule
\end{tabular}
\caption{Exact-integer regression checks. Counts refer to phase or ray-family tests, not time steps. The extra-ray check concerns the overcover against single-index families; nested macroperiod exclusion is proved algebraically in Sections~\ref{sec:macro}--\ref{sec:shift}.}
\label{tab:audit}
\end{table}

\section{Discussion and limitations}
The new result proves the formerly conjectural all-parameter giant-period family of \cite{previous}. It is analytically stronger than extending the finite certificate grid: the proof eliminates arbitrary outer-index interactions through the Lucas phase selection and synchronization identities. In particular Lemma~\ref{lem:macroself} gives a same-phase proof of absence of inter-macroperiod self-rays independent of a large-$L$ geometric bound. The positive terminal signal is a consequence of a single verified physical hit followed by an exact translation relation, not an assumed periodic boundary condition.
 
The proof uses the oddness of $m$ (hence of $r=3m$) in the cross-phase classification. It does not classify even $m$, arbitrary $r$, other separation classes, or other initial memory fields. A complete two-ant classification beyond the preceding finite parameter result, higher-multiplicity scattering, and non-collinear embeddings remain open. Nor do we assert conclusions about the dynamical behaviour of ordinary Langton ants or of physical matter.

\paragraph{Data and code availability.}
The accompanying supplementary reproducibility archive contains the independent Python scripts, outputs of the regression runs, and the previous 90 certificates needed for exact comparison. The analytic theorem does not require execution of those programs. The earlier finite-parameter verification materials are referenced in \cite{previous}; the new paper-specific verification archive is available at \url{https://github.com/daesaka/langton-giant-period-verification}.

\paragraph{AI assistance.}
The human contributor directed the investigation and revisions. Generative AI (ChatGPT) was used extensively in derivation, implementation, verification and preparation of the text, which is primarily AI-generated. No independent human verification, external peer review or proof-assistant formalization is claimed.

\end{document}